\documentclass{amsart}
\usepackage[a4paper,margin=0.98in,top=0.89in,bottom=0.89in]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,mathtools,lmodern,booktabs,xcolor,xurl}\usepackage[expansion=false]{microtype}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,hypertexnames=false]{hyperref}
\usepackage{longtable,array,calc}

\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}

\title[Growing memory and structured repair]{Growing memory in digit constructions\\and structured repair of additive bases}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{24 December 2026\quad \href{https://doi.org/10.5281/zenodo.25606453}{doi:10.5281/zenodo.25606453}}

\begin{document}
\begin{abstract}
Digit rules can produce many dependent sums from a small collection of random entries. We quantify both the cost of limited memory and the probability that such a rule misses prescribed targets. A layered rule accepting the prefixes of a basis with finite upper mean square must have width $W_n$ satisfying $W_n^2\log(2W_n)\gg n$. For random cyclic paths with $k$ colors we prove a relative avoidance law for any fixed number of distinct targets and a Poisson limit in the covering window. We compute the leading contribution of complete matches between different triples. For repair we bound the cost of rounding a fractional energy minimum and the information needed by a successful rule at fixed $k$. An application gives a cyclic covering construction with prescribed digit structure.
\end{abstract}
\maketitle
For a finite set $A$ in an abelian group let $r_{h,A}(t)$ count ordered representations with repetitions and $E_h(A)=\sum_t r_{h,A}(t)^2$. The finite model motivating this work asks for $3A$ to cover a group of order $N$ while $E_3(A)=O(N)$. At this scale one must have $|A|\asymp N^{1/3}$, by counting and Cauchy--Schwarz. We separate three questions. How much memory must a digit rule use? What fraction does an explicit family of rules miss? Can the omitted targets be grouped so that repairing them keeps the energy small?

\paragraph{Scope of the energy comparison.}
Cardi \cite[Theorem 1]{Cardi} and MacKenzie \cite[Theorem 1]{MacK} give integer bases with ordered second moment $O_r(x\log\log(10x))$. More directly, MacKenzie \cite[Theorem 2]{MacK} obtains $E_r=O_r(N\log\log(10N))$ on every cyclic modulus $N$. This improves on the unrestricted energy order of our $(16+o(1))N(\log N)^2$ application. The purpose of the latter is to measure the cost of a specific random core and grouped repair. MacKenzie's strict digit-graph and constant-multiplicity tiling obstructions impose coordinate or tiling conditions. Our width estimate instead uses exchanges between accepting paths and permits different rules at every layer. The probabilistic estimates below depend on the cyclic adjacency of shared table entries.

\section{Digit blocks}

Consider two accepted words and cut both at the same positions. If their paths enter and leave a block in the same states, the two intervening strings may be exchanged. This produces an equal sum before any carries are computed. Our first result measures how often such exchanges are possible. The second part of the paper reverses the question and asks how to construct a family with enough memory to keep these collisions infrequent.

For $b\ge2$ identify words of length $n$ with $[0,b^n)$, allowing leading zeros. A layered rule reads the digits in a fixed order, one per layer, and has at most $W$ states per layer. A word is accepted if there is a labeled path between allowed starting and terminal states. Edges and their labels may vary arbitrarily between layers. Fix just one accepting path per accepted word. Let $A$ be the nonempty set accepted, $k=|A|$. For $h\ge2$ let $E_h(A)$ count ordered equal-sum pairs of $h$-tuples. Our argument also works for a sum in any abelian group of separate contributions from the digit positions, with multiplicity if the encoding is not injective. All logarithms in this section are natural.

\pdfbookmark[2]{Theorem 1}{res1}
\begin{theorem}\label{swap}
Partition the layers into $J$ consecutive blocks of length at most $L$. Then
\[
 \frac{E_h(A)}{k^h}\ \ge\
 2^{\displaystyle\frac{(\log k-J\log(2W^2))_+^2}
 {J W^2 (L\log b)^2}} .
\]
\end{theorem}
\begin{proof}
Choose an accepted word uniformly. In block $j$ denote its digit string by $X_j$ and the ordered pair of boundary states by $S_j$. For a state pair $s$ of positive probability let $\pi_s$ be its probability and $p_s$ the conditional distribution of the block. Suppress the block index in these symbols. Put $d_j=\sum_s\pi_s(1-\max_x p_s(x))$.

Given $s$, encode first whether the block equals a most probable string, with ties settled in advance. Only on failure need one encode a string of at most $L$ digits. The entropy chain rule gives
\[
 H(X_j)\le H(S_j)+H(X_j\mid S_j)
 \le 2\log W+\log 2+d_j L\log b.
\]
Subadditivity gives $\log k\le\sum_j H(X_j)$ since the blocks determine the word. Thus $\sum_jd_j\ge(\log k-J\log(2W^2))_+/(L\log b)$.

Take two independent accepted words. The probability they have the same two boundary states in block $j$ and different block strings is
\[
 \sum_s\pi_s^2(1-\sum_x p_s(x)^2)
 \ge\sum_s\pi_s^2(1-\max_x p_s(x))^2
 \ge d_j^2/W^2 .
\]
The last step is Cauchy--Schwarz over at most $W^2$ pairs. For every such block one may interchange the two subpaths independently. Even adjacent interchanges respect both boundary states. The choices give distinct ordered pairs because differing blocks carry different strings. The digit contributions to the sum are unchanged position by position. This argument does not require carry independence.

If $J_*$ counts these blocks for the first two words of a uniform ordered $h$-tuple, at least $2^{J_*}$ ordered tuples have its sum. Average, use Jensen and then $\sum d_j^2\ge(\sum d_j)^2/J$. This proves the claim.
\end{proof}

\pdfbookmark[2]{Corollary 2}{res2}
\begin{corollary}\label{width}
Fix $b,h$ and $\eta>0$. For $k\ge\eta b^{n/h}$ and $n$ sufficiently large compared with $\log(2W)$,
\[
 \log(E_h(A)/k^h)\gg_{b,h}
 \frac{n}{W^2\log(2W)} .
\]
In particular bounded width forces a power loss in $b^n$. Any order-$h$ asymptotic basis with upper mean square finite must have
$W_n^2\log(2W_n)\gg n$ for any such sequence of rules accepting exactly its prefixes $A\cap[0,b^n)$.
\end{corollary}
\begin{proof}
Use $L=\lceil 4h\log(2W^2)/\log b\rceil$ and $J=\lceil n/L\rceil$. For $n\ge L$ we have $J\le2n/L$ and $J\log(2W^2)\le n\log b/(2h)$. For sufficiently large $n$ the numerator before squaring is at least $n\log b/(3h)$. This proves the estimate. If $n<L$ the width condition already holds up to an absolute adjustment depending on $b,h$.

A basis represents $b^n-O(1)$ integers below $b^n$ from its prefix, so $k^h\ge b^n-O(1)$. The prefix energy is bounded by the full sum of squared counts up to $hb^n$, hence is $O(b^n)$ under the square-mean hypothesis. Apply the estimate. A fixed finite automaton for ordinary base-$b$ expansions can be made to ignore leading zeros using boundedly many extra states. This proves the automatic-set exclusion. The same reasoning applies to any accepted subset of the prefix containing at least $\eta b^{n/h}$ elements.
\end{proof}

Bell, Hare and Shallit \cite{BHS} studied when automatic sets are additive bases. The extra requirement here concerns collisions. For a digit construction the estimate quantifies how much state information is needed even when the transition rules can be redesigned at every length. It does not provide a construction at or above the indicated width.

\section{Random cyclic digit tables}
We now use $k$ for a number of colors. Take $d\ge2$, $q\ge5$ coprime to six, $B=q^3$, $M=q^d$ and $N=B^d=M^3$. The ambient group is $\mathbb Z/N\mathbb Z$. Independently choose uniform base-$B$ digits
\[
 L_{c,i}(a,b),\quad 1\le c\le k,\quad i\in\mathbb Z/d\mathbb Z,\quad 0\le a,b<q .
\]
A label $x=(c,u_0,\ldots,u_{d-1})$ has $q$ choices of each symbol. Use $u_d=u_0$ and set
\[
 X(x)=\sum_{i=0}^{d-1} B^i L_{c,i}(u_i,u_{i+1}),\qquad A=\{X(x):x\text{ a label}\}.
\]
Write $Z=N-|3A|$. The input has $kdq^2$ random digits, shared among $kM$ paths. Independent point sampling has classical threshold laws \cite{GL}; here two paths can share long runs of digits. The wrap from the last symbol to the first will charge an additional matching constraint at the boundary of a proper run.

\pdfbookmark[2]{Theorem 3}{res3}
\begin{theorem}\label{random}
As $N\to\infty$ suppose $k^3=O(\log N)$ and
\begin{equation}\label{range}
                 (k^5d+k^2d^2)/q^2=o(1).
\end{equation}
Then
\[
 |A|=(1+o_{\mathbb P}(1))kM,\qquad
 \mathbb E E_3(A)\le (k^6+6k^3+o(1))N .
\]
For each fixed $\ell\ge1$, uniformly in distinct targets $t_1,\ldots,t_\ell$,
\[
 \Pr(t_1,\ldots,t_\ell\notin 3A)=(1+o(1))\exp(-\ell k^3/6).
\]
Put $\mu=N\exp(-k^3/6)$. If $\mu\to\infty$ then $Z/\mu\to1$ in probability. If $\mu\to\lambda<\infty$ then $Z$ converges in law to a Poisson variable of mean $\lambda$. For $k\to\infty$, $E_3(A)/(k^6N)\to1$ in probability.
\end{theorem}

\begin{proof}
We sample labels with replacement independently of the digit tables. We estimate loss of cardinality first. For the subsequent pair estimates we keep the full label space, including repetitions. In \eqref{range}, the first term pays for sharing a single table index. The second pays for complete matches between two triples that are different as multisets. A proper matching set of edges has endpoints. A complete match closes around the cycle and requires a separate argument. We use these bounds for rare events before returning to the memory requirement.

\smallskip\noindent\textbf{1. Loss from identifying labels.}
Take two independent uniform labels. At an edge $i$ their table entries coincide as indices if the colors and both endpoint symbols agree. Given the labels, equality of the outputs has probability $B^{-m}$ if precisely $m$ edges have distinct indices. For $m=0$ the labels agree. For a specified nonempty proper set of $m$ mismatches, matching the remaining edges fixes at least $d-m$ symbols of the second label. Its probability is at most $q^{-(d-m)}$. This bound holds also for $m=d$. Thus the probability of distinct labels giving equal outputs is at most
\[
 M^{-1}\big((1+q^{-2})^d-1\big)=O(M^{-1}d/q^2).
\]
Multiplication by $(kM)^2$ bounds the expected number of losses by $o(kM)$. Markov's inequality gives the size assertion.

\smallskip\noindent\textbf{2. Two triples and carries.}
Take two independent uniform ordered triples of labels. A match at $i$ means equality of the two multisets of three table indices at $i$. Let $L$ count matched edges. Conditional on the labels, the probability of equality of the two triple sums is at most $B^L/N$. At an unmatched edge the difference has a coefficient among $\pm1,\pm2,\pm3$, a unit modulo $B$. Reveal the tables from low to high digits, fixing the incoming carry difference at each step. Compare the proof of \cite[Lemma~4]{Words}, where the known carry translates a Poisson residue whose distribution must be estimated. Here at an unmatched edge, reveal all entries except one with unit coefficient $a$. The digit difference is $aU+c\pmod B$, with $c$ known and $U$ uniform. The conditional probability of equality at this digit is exactly $1/B$. At matched edges use the bound one.

For two specified target sums the analogous bound is $B^L/N^2$. At an unmatched edge the two multiplicity rows are independent modulo every prime dividing $B$. Indeed both sum to three so proportionality would force equality, and all entries lie between zero and three. A nonvanishing two-column minor for each prime gives surjectivity modulo each prime power and then modulo $B$ by the Chinese remainder theorem. The local pair is uniform even after the past is exposed. At a matched edge one of the two digit equations alone costs $1/B$. These arguments apply also to repeated labels. Any one triple has a uniform sum.

\smallskip\noindent\textbf{3. Proper matching runs.}
Fix a nonempty proper set of $s$ edges on the cycle with $a$ runs of consecutive edges. This convention includes two parallel cyclic edges for $d=2$. To witness all these matches choose a matching permutation of the three paths on each edge. A single matched edge already prescribes the entire ordered color triple of the second sample once its matching permutation and the first sample are specified. This costs $k^{-3}$ once, even with repeated colors. Ignore subsequent color constraints for the upper bound. The second triple has $s+a$ constrained vertices, each costing $q^{-3}$ when consistent. On an interior vertex a change of permutation requires equality between at least two symbols of the first triple, costing at most $1/q$. Changes at different vertices impose independent constraints. For a run of length $\ell$, the first edge has six choices of permutation. At each of the $\ell-1$ interior vertices either keep that permutation or change it to one of five others. Choosing exactly $j$ changes and averaging over the first triple gives the factor
\[
 6\sum_{j=0}^{\ell-1}\binom{\ell-1}{j}5^j q^{-j}=6(1+5/q)^{\ell-1}.
\]
For a fixed permutation word the switch tests involve only symbols of the first triple. The color constraint does not expose any symbols of the second. The second triple still has three independent symbols at each of the $\ell+1$ vertices. Its probability of following the prescribed values is $q^{-3(\ell+1)}$ when the constraints are consistent. Distinct runs share no vertex. Multiplying and using $\sum\ell=s$ gives the bound
\[
 k^{-3}6^a(1+5/q)^{s-a}q^{-3(s+a)} .
\]
There are at most $2\binom d{2a}$ sets with $a$ runs, by marking the boundary switches. Bounding exact match patterns by these inclusive events and multiplying by $B^s$ gives
\[
 \mathbb E[B^L\mathbf1_{\{0<L<d\}}]\le
 2k^{-3}e^{5d/q}\sum_{a\ge1}\binom d{2a}(6/q^3)^a=O(d^2/(k^3q^3)).
\]
The last estimate follows by the exponential series since $d/q\to0$.

\smallskip\noindent\textbf{4. Complete matches.}
Let $U$ be the event of the same unordered triple of labels, including multiplicities. Its probability is at most $6/(kM)^3$. On $\{L=d\}\setminus U$ no constant permutation can witness the matches, since it would identify all symbols and colors. Keep the closing vertex in the count. At each edge choose a permutation identifying its three entries in the second triple with the corresponding entries in the first. If the cyclic word of permutations changes at $j$ vertices, there are at most $6\binom dj5^j$ such words. Indeed one may prescribe the initial permutation and the change positions, then allow at most five successors per change, ignoring the final return restriction in this upper bound. A nonconstant cyclic word has $j\ge2$.

At a specified change the two permutations prescribe different source indices for some position. The corresponding symbols of the first sample must agree at that vertex. The symbol constraints at the $j$ changed vertices cost at most $q^{-j}$ by independence. At the first change the two source paths must also have equal colors, an independent condition of probability $1/k$. Once the first sample is given, the entire second triple is prescribed by the word, if consistent, with probability $k^{-3}q^{-3d}$. No conditioning on $U^c$ is used in estimating these probabilities. Summing over possible words gives
\begin{equation}\label{switch}
 B^d\Pr(L=d,\ U^c)\le\frac6{k^4}\big((1+5/q)^d-1-5d/q\big)
       =O\left(\frac{d^2}{k^4q^2}\right).
\end{equation}
The factor $k^{-4}$ comes from one equality in the first sample and three prescribed colors in the second. It does not require independent color tests at successive switches.

Combining Steps 3 and 4 gives
\[
 \mathbb E B^L\le1+6/k^3+
 O\left(\frac{d^2}{k^3q^3}+\frac{d^2}{k^4q^2}\right).
\]
After multiplication by $k^6$ the two errors are $o(1)$ by \eqref{range}, since $k/q\to0$.
The labeled multiset dominates the support in every representation count. Multiplying the single equality estimate by $(kM)^6$ proves the expected energy bound. For $k\to\infty$, the lower bound $|A|^6/N$ divided by $k^6N$ tends to one in probability and is bounded by one. Its expectation tends to one as well, so the normalized nonnegative excess tends to zero in mean.

\smallskip\noindent\textbf{5. Rare events.}
Index events $F_i$ by unordered triples of labels with repetition. The event is that the sum belongs to the given $\ell$-element target set. Each has probability $p_0=\ell/N$. Join two different events if they use a common table index. Nonadjacent families with no connecting edge depend on disjoint random variables. Let $D$ denote the maximum sum of the probabilities over a closed neighborhood, $\Lambda=\sum_i p_0$, and let $\Delta$ sum $\Pr(F_i\cap F_j)$ over ordered adjacent pairs. Then
\[
 \Lambda=p_0\binom{kM+2}{3}=\ell k^3/6+o(1),\qquad
 D=O_\ell(k^2d/q^2+1/N).
\]
Indeed a fixed entry at one edge is used by $M/q^2$ labels and the other two labels are free. There are at most $3d$ entries in a triple. In bounding $\Delta$ we can overcount by ordered triples, still excluding $U$. With $L=0$, sharing any entry has probability at most $9d/(kq^2)$, since a specified pair of paths must have equal colors and agree at two distinct vertices. With $L>0$ use the two weighted estimates above. The pair target bound gives
\[
 \Delta=O_\ell\big(k^5d/q^2+k^3d^2/q^3+k^2d^2/q^2\big)=o(1).
\]
Here the middle term is $k/q$ times the last one, so \eqref{range} controls all three errors. Also $D\Lambda=O_\ell(k^5d/q^2+k^3/N)=o(1)$.

\smallskip\noindent\textbf{6. Relative error in avoidance.}
For a set $S$ of other events let $Q_S$ be their joint avoidance. For large $N$, $D<1/4$. Induct on $|S|$ to get $\Pr(F_i\mid Q_S)\le p_0/(1-2D)\le2p_0$. Positivity of avoidance for the next size follows by multiplying successive conditional probabilities of avoidance. To see the bound, first condition on avoidance of the nonneighbors $T$ of $i$ in $S$, which leaves $F_i$ independent. If $S\setminus T$ is nonempty, its conditional union probability is at most $2D$ by induction. If empty, independence suffices. More explicitly, with $U=S\setminus T$,
\[
 \Pr(F_i\mid Q_S)=
 \frac{p_0-\Pr(F_i\cap\bigcup_{j\in U}F_j\mid Q_T)}
      {\Pr(Q_U\mid Q_T)}.
\]
The numerator is nonnegative and at most $p_0$. The denominator lies in $[1-2D,1]$. This identity also specifies which conditioning is used in the reverse estimate.

For a lower bound subtract from $p_0$ the sum over $j\in S\setminus T$ of $\Pr(F_i\cap F_j\mid Q_T)$. This bounds $\Pr(F_i\mid Q_S)$ below because the final denominator is at most one. Each subtracted term is at most $\Pr(F_i\cap F_j)/(1-2D)$. Indeed first remove the neighbors of $j$ from $T$, leaving an avoidance event independent of the pair, and then restore those neighbors using the upper bound. Order the events arbitrarily and take $S$ to be the predecessors. Summing logarithms of the successive conditional avoidance probabilities now gives
\[
 \log\Pr(\text{no hit})=-\Lambda+O(D\Lambda+\Delta+p_0\Lambda).
\]
Indeed, if $a_i$ denotes the conditional hit probability in this order, then $\sum_i a_i^2\le 2p_0\sum_i a_i=O(p_0\Lambda)$. This controls the logarithmic remainder. Also $\Lambda=\ell\binom{kM+2}{3}/N=\ell k^3/6+O_\ell(k^2/M)$, so the error in the exponent tends to zero. Exponentiation gives the relative estimate even for growing $k$. Summing it over ordered tuples of $\ell$ distinct targets gives $\mathbb E (Z)_\ell=(1+o(1))\mu^\ell$ for falling factorials. The first two moments yield concentration for diverging $\mu$. The factorial moment criterion gives the Poisson assertion, with Markov's inequality sufficient at zero.
\end{proof}

\smallskip\noindent\textbf{7. Actual memory.}
Let $q=5^r$ with $r=\lceil(4/3+\gamma)\log_5 d\rceil$ for fixed $\gamma>0$ and let $d$ tend to infinity. Since $\log N=O(d\log d)$, for $k^3=O(\log N)$ we have
\[
 (k^5d+k^2d^2)/q^2=O(d^{-2\gamma}(\log d)^{5/3})=o(1).
\] Thus $n=3rd$ base-five digits suffice. Read low digits first. At each block boundary remember the color, initial symbol and current symbol. Guess the next symbol and check the corresponding digit label across $3r$ layers, requiring return to the initial symbol at the end. There are at most $kq^2$ boundary states and $kq^3$ choices to store inside a block. Both the width and random input length are polynomial in $\log N$. These are length-dependent rules. No consistency between prefixes of different lengths is claimed.

\subsection*{The first off-diagonal term}
The following refinement is independent of the avoidance estimate once \eqref{switch} has been proved. It explains why the two-switch case cannot in general be discarded.

\paragraph{Claim.}
For $d\ge2$ with $d/q\to0$, uniformly in the number $k$ of colors,
\begin{equation}\label{leading}
 B^d\Pr(L=d,\ U^c)=
 \frac{9d(d-3)_+}{k^4q^2}+O\left(\frac{d^3}{k^4q^3}\right),
 \qquad (x)_+=\max(x,0).
\end{equation}
\begin{proof}
Call a vertex a collision if two of the three first-sample symbols there agree. In the leading configuration exactly two vertices have collisions. At each of them precisely one pair agrees and it is the same pair at both vertices. At all other vertices the three symbols are distinct.

A witnessing permutation can change only at a collision. With exactly two changes it is constant along each of the two complementary arcs, so the relative permutation at the second change inverts that at the first. At a simple collision the only nonidentity possibility is the transposition of the equal pair. The colors of these two paths must coincide. If the vertices are adjacent, the shorter arc consists of a single edge, and the swap changes neither endpoint data there. The second sample then agrees globally up to permutation. This also treats the parallel edges when $d=2$.

For nonadjacent vertices each arc contains a vertex with three distinct symbols. Consequently the two permutations are uniquely read off from the second sample on those two interiors. Each of the six initial permutations gives one distinct ordered second sample outside $U$. There are $d(d-3)_+/2$ unordered choices of vertices and three choices of pair. At either vertex the specified pair alone is equal with probability $(q-1)/q^2$. At every other vertex the three symbols are distinct with probability $(q-1)(q-2)/q^2$. The color condition costs $1/k$. Multiplying by $6/(k^3B^d)$ for the second sample and by $B^d$ gives exactly
\[
 \frac{9d(d-3)_+}{k^4}
 \left(\frac{q-1}{q^2}\right)^2
 \left(\frac{(q-1)(q-2)}{q^2}\right)^{d-2}.
\]

Words with at least three changes cost $O(k^{-4}(d/q)^3)$ by the tail of the binomial sum in \eqref{switch}. For a fixed word with two changes, the two required equalities at its changed vertices cost $q^{-2}$. A triple equality at either vertex or another collision elsewhere costs an additional $O(d/q)$ conditionally, since the third symbol at either changed vertex and all other vertices are still free. The color and prescribed-sample factors are unchanged. Summation over $O(d^2)$ words bounds the remaining contribution by the stated error. Expanding the displayed main term with relative error $O(d/q)$ proves \eqref{leading}.
\end{proof}

\paragraph{Two finite counts.}
For one color and $d=4,5$ the respective numbers of ordered pairs of triples in $\{L=d\}\setminus U$ are
\begin{align*}
 &12q^4(q-1)^2(3q^4+8q^2-20q+8),\\
 &30q^6(q-1)^2(3q^5+20q^3-50q^2+32q-6).
\end{align*}
Here is a finite algorithm to verify these polynomials. At a vertex rename the first triple's symbols in order of first appearance. Its pattern is one of $000,001,010,011,012$. The second triple must permute that pattern, giving $1+3+3+3+6=16$ local states. Enumerate all $16^d$ state sequences. Retain equality of the multisets of three directed symbol pairs across every edge, including the closing one. Discard sequences with identical unordered triples of full words. Each vertex using $j$ distinct symbols contributes $q(q-1)\cdots(q-j+1)$ choices independently. Multiplying these factors and summing gives the displayed polynomials. Local renaming preserves every edge test because both samples use the same renaming at each endpoint. The supplied \texttt{partition\_enumeration.py} checks coefficients. At $q=5$ this gives $237\,960\,000$ and $80\,842\,500\,000$, respectively. The separate \texttt{run\_counts.py} computes these counts by closed walks on actual symbol columns.

\section{Random choices with guaranteed coverage}
Let $G$ be a finite abelian group of order $N$. For a nonnegative weight $w$ put
\[
 E_h(w)=\|w^{*h}\|_2^2
 =N^{-1}\sum_\chi |\widehat w(\chi)|^{2h}
\]
with unnormalized Fourier transforms. The following rounding statement permits dependence inside a repair for a group of targets.

\pdfbookmark[2]{Theorem 4}{res4}
\begin{theorem}\label{round}
There are $s$ independent random lists $B_i$ of at most $b_0$ elements each. Entries of one list may be dependent. Let $w$ be the expected counting function of their concatenation and $B$ its underlying set. For fixed $h,b_0$,
\[
 \mathbb E E_h(B)\ll_{h,b_0} s^h+E_h(w).
\]
In particular suppose $E_h(A)=O(N)$ and the omitted targets of $hA$ are covered by $s=O(N^{1/h})$ target groups $T_i$. Suppose every allowed list at $i$ gives $T_i\subseteq h(A\cup B_i)$ and independent choices satisfy $E_h(w)=O(N)$. Then there exists a completion with energy $O(N)$.
\end{theorem}
\begin{proof}
Use the list counts as an upper bound on the set counts. Partition the $2h$ slots of an energy equation according to equality of their list indices. If there are $r$ singleton blocks, there are at most $(2h-r)/2$ other blocks. Choose their indices, reveal their lists and choose their entries. There are at most $O_{h,b_0}(s^{h-r/2})$ choices for $s\ge1$.

Each of the remaining indices is distinct from those revealed and from the other singletons. By independence, averaging contributes the product of the individual expected counting functions. Relax the distinctness condition \emph{after} taking that product, using the deterministic expected functions for the extra terms. Nonnegativity bounds the resulting count for the required signed sum by a coefficient of a convolution of $r$ copies of $w$ or its reflection. Fourier inversion and the power mean inequality bound it by
\[
 N^{-1}\sum_\chi|\widehat w(\chi)|^r\le E_h(w)^{r/(2h)}
\]
for $r>0$, with bound one for $r=0$. The product is at most $\max(s^h,E_h(w))$. There are only boundedly many partitions. The empty case is immediate. Some realization meets the expectation bound and covers by the deterministic group conditions. Monotonicity followed by the Fourier triangle inequality gives the bound for $A\cup B$.
\end{proof}

\paragraph{How to use the criterion.}
For $h=3$ and a proposed grouping, one may enumerate $R_i=\bigcap_{t\in T_i}(t-A-A)$ and select a distribution on each nonempty $R_i$. For one-point lists, minimizing $E_3(\sum_i\mu_i)$ over the probability simplexes is convex, since the objective is the sixth power of a norm of a linear image. A sufficient certificate is $\|\sum_i\mu_i\|_\infty=O(N^{-2/3})$ when $s=O(N^{1/3})$, by bounding one factor in the equal-sum equation by its maximum and summing the other five. Finding the target groups remains a separate requirement. For a two-point list $(x,t_i-x)$ with uniform $x$ and $T_i\subseteq A+t_i$, the expected weight is $2s/N$ and the proof recovers the earlier structured repair lemma. More generally each pair may be restricted to a menu if its aggregate expected energy stays small.

\paragraph{An independence pitfall.}
For fixed $A,R$ the miss probability for a uniform target is exactly $1-|A+A+R|/N$. The product of individual miss probabilities need not be a lower bound. In $\mathbb F_p^3$ take $A$ the union of two coordinate axes and $R$ the third. The actual probability is zero, whereas $(1-|A+A|/N)^{|R|}$ is positive. These sets have high energy. The example refutes the probabilistic inference from cardinality alone. A union bound with a separately proved uniform miss fraction remains valid.

\section{Fractional energy and completion of the digit sets}
Let $A$ be nonempty and partition the holes into $s$ nonempty groups $T_i$. For each group prescribe a nonempty menu $R_i\subseteq\bigcap_{t\in T_i}(t-A-A)$. Independently of all optimization, \emph{every} simultaneous selection $b_i\in R_i$ covers all targets with the enlarged set. Write $\delta_b$ for a unit point mass. Consider the convex problem
\[
 F_*=\min_{\mu_i\in\mathcal P(R_i)}
 E_3\left(1_A+\sum_i\mu_i\right),
 \qquad \mathcal P(R_i)=\{\mu\ge0:\operatorname{supp}\mu\subseteq R_i,\ \sum_x\mu(x)=1\}.
\]
Adding $1_A$ includes the cost of mixed sums. The minimum exists by compactness. Count selections with multiplicity in the next comparison, allowing arbitrary overlaps between menus.

\pdfbookmark[2]{Theorem 5}{res5}
\begin{theorem}\label{combine}
Let $I_*$ be the minimum of the same objective with each $\mu_i$ a unit point mass. There is an absolute constant $C$ such that
\[
 \frac{(|A|+s)^6}{N}\le F_*\le I_*\le C(F_*+s^3).
\]
If $|A|\ge cN^{1/3}$ then $I_*\ll_c F_*$. When the menus are disjoint, $I_*$ is the minimum ordinary energy of the resulting sets. If $s=o(|A|)$ and $F_*=(1+o(1))E_3(A)$ then $I_*=(1+o(1))E_3(A)$.
\end{theorem}
\begin{proof}
The trivial Fourier character gives the first inequality and relaxation gives the second. At a minimizer write $w=\sum_i\mu_i$. Pick independently and let $b$ count the resulting list with multiplicities. By the proof of Theorem~\ref{round},
$\mathbb E E_3(b)\ll s^3+E_3(w)$. There is an outcome attaining this upper bound. Apply the triangle inequality for the Fourier sixth norm and monotonicity to $1_A+b$, using $E_3(w),E_3(A)\le F_*$. For the comparison with $s^3$, use $(|A|+s)^6\ge64|A|^3s^3$. No allowed shift lies in $A$, since each group contains a hole. Thus pairwise disjoint menus give ordinary sets.

Finally $E_3(w)\le F_*-E_3(A)$ by expanding the nonnegative counts in physical space. Since $E_3(A)\ge |A|^3$ from identical ordered triples, the last hypotheses give $\mathbb E E_3(b)=o(E_3(A))$. The same triangle inequality now gives the asymptotic assertion. The rounding can be made deterministic by fixing one successive choice at a time with conditional expectation of $E_3(b)$ no larger than its current value. Each conditional expectation is a finite sum obtained by expanding six slots.
\end{proof}

\pdfbookmark[2]{Corollary 6}{res6}
\begin{corollary}\label{singleton}
For singleton groups with the full menus $R_t=t-A-A$, one has
\[
 F_*\le (1+s/|A|)^6 E_3(A).
\]
For the random digit core of Theorem~\ref{random}, choose $k=\lceil(4\log N)^{1/3}\rceil$ and assume \eqref{range}. With probability tending to one, there is a completion $C\supseteq A$ with
\[
 |C\setminus A|\le (1+o(1))M,\qquad
 3C=\mathbb Z/N\mathbb Z,\qquad
 E_3(C)=(16+o(1))N(\log N)^2.
\]
\end{corollary}
\begin{proof}
One feasible distribution for $t$ is that of $t-a-a'$ with independent uniform $a,a'\in A$. The modulus of its transform at $\chi$ equals $|\widehat{1_A}(\chi)|^2/|A|^2\le|\widehat{1_A}(\chi)|/|A|$. Sum this inequality over the groups and add the core. Taking sixth powers and averaging gives the bound.

Here $\mu\le M$. The first two factorial moment estimates give $\mathbb E Z\le(1+o(1))M$ and $\operatorname{Var}Z=o(M^2)$, hence $s=Z\le (1+o(1))M$ with probability tending to one. On the same event, up to probability $o(1)$, $|A|\sim kM$ and $E_3(A)\sim k^6N$. Thus $s=o(|A|)$ and Theorem~\ref{combine} applies. Dropping duplicate selections only decreases energy and the core alone supplies the matching lower bound.
\end{proof}

For comparison, $k=\lceil(6\log N+\sqrt{\log N})^{1/3}\rceil$ gives coverage without repair with high probability and energy $(36+o(1))N(\log N)^2$ in this same model. The comparison concerns two choices of parameters. There is no claim that either constant is optimal among cyclic bases. The encoded core has small width for the example following Theorem~\ref{random}. The repair may add one separate path per selected point.

\paragraph{The fixed-color problem.}
For fixed $k$, typical cores miss $(e^{-k^3/6}+o(1))N$ targets and there exist such cores with $E_3(A)=O_k(N)$ by Markov's inequality. Any added set of $s$ points that completes such a core must satisfy
\[
 Z\le 3s(|A|+s)^2 .
\]
This counts triples involving at least one added point. It requires $s\gg_k M$. Conversely $O_k(M)$ groups with $F_*=O_k(N)$ would suffice by Theorem~\ref{combine}. In a one-shift grouping this requires groups of average size $\gg_k M^2$, on the same scale as the full support of the pair sums. The estimates do not give these groups. Arbitrary completions may also use two or three new points together.

\section{How much must a repair depend on the core?}
Fix $k$, a real $C>0$ and $0<\eta\le1$. For a deterministic repair set $R$ with $|R|\le CM$, consider two success requirements:
\begin{enumerate}
\item The one-shift model asks for coverage by $3A\cup(2A+R)$.
\item The unrestricted model asks for coverage by $3(A\cup R)$. Here assume $|3R|\le(1-\eta)N$.
\end{enumerate}
In the first model take $\eta=1$. The restriction in the second is automatic for some fixed $\eta>0$ when $C^3<6$, by counting unordered triples with repetition.

\pdfbookmark[2]{Theorem 7}{res7}
\begin{theorem}\label{information}
Under the hypotheses of Theorem~\ref{random} there are constants $\beta,\gamma>0$ depending only on $k,C,\eta$ such that the probability of leaving fewer than $\beta N$ holes with a given $R$ is at most $\exp(-\gamma q^2/d)$ for all large $N$. The estimate holds separately for each model. Even after seeing the tables, choosing from any predetermined family of $\exp(o(q^2/d))$ such sets leaves at least $\beta N$ holes with probability tending to one.

More generally let $R$ be chosen using the random core and any extra randomness, subject to the size and model restrictions almost surely. If the probability of leaving fewer than $\beta N$ holes is $\delta$, then the mutual information in natural units satisfies
\[
 I(A;R)\ge \delta\gamma q^2/d-\log 2 .
\]
\end{theorem}
\begin{proof}
First hold $R$ fixed. In the first model test all targets. In the second test only those outside $3R$. For a given tested target form one event for each allowed unordered triple from the disjoint alphabet of $kM$ labels and $|R|$ fixed elements. Use only triples containing a label. Each event has probability $1/N$ by the digit argument, since one nonzero multiplicity is a unit. Their total mass is at most $\binom{kM+|R|+2}{3}/N\le K=(k+C+2)^3$.

The same dependency graph has closed neighborhood mass $O_{k,C}(d/q^2)$, since after specifying a shared entry one chooses at most $M/q^2$ labels using it and two more symbols of the enlarged alphabet. The conditional upper bound in Theorem~\ref{random} now bounds each successive hit probability by $2/N$ even given avoidance of its predecessors. The target is therefore missed with probability at least $(1-2/N)^{KN}\ge e^{-4K}$ for large $N$. The expected number of holes is at least $2\beta N$ with $\beta=\eta e^{-4K}/2$.

Changing one digit entry changes at most $M/q^2$ label values. Only triples involving an affected label matter, so the number of holes changes by at most $6(k+C)^2N/q^2$, counting both old and new targets. Reveal the $kdq^2$ independent entries one at a time. The conditional expectation martingale has increments of conditional range at most this same bound $b$. Indeed the unrevealed entries can be coupled identically for all values of the next one. By convexity of the exponential, a centered variable of range $b$ has exponential moment at most $\exp(t^2b^2/8)$: the second derivative of the log moment is a tilted variance, at most $b^2/4$, and its value and first derivative at zero vanish for the log moment. Iterate conditionally, apply Markov's inequality to the lower tail and optimize $t$ to get
\[
 \Pr(\text{fewer than }\beta N\text{ holes})\le
 \exp\left(-\frac{2\beta^2 N^2}{kdq^2 b^2}\right).
\]
This gives the claimed $\gamma$ and the predetermined-family bound by a union bound.

Under the product of the marginals of $(A,R)$ the same event has probability $v\le e^{-\gamma q^2/d}$ by averaging the fixed-set bound. Under the joint law it has probability $\delta$. Apply the log-sum inequality separately to the event and its complement in the relative entropy defining mutual information. The result is at least
$\delta\log(1/v)-\log2$, since binary entropy is at most $\log2$. This proves the assertion, with the usual limiting convention for zero probabilities.
\end{proof}

For example, in the one-shift model a fixed list of $O(M)$ pairwise disjoint menus of bounded size can still encode exponentially many selections. The theorem limits the number of \emph{complete selections} available in advance. It does not exclude a grouping computed from the holes. For the polynomial-width example above, scanning all polynomially many single offsets applied to a fixed repair template is insufficient. In fact $q^2/d\gg\log N$ there, so the union bound even permits all $N$ translations.

\section{Five exact finite completions}
The computation uses seed 1192 for the core. While more than $2|A|$ holes remain, sample 128 shifts by subtracting a random supported pair sum from a random hole. Keep one maximizing the number covered and assign those holes to it. On the remainder sample 96 shifts covering a pivot. Choose two with largest common coverage and group that intersection. Retain up to twelve feasible shifts per such group. Discard each group from the uncovered set before continuing.

For a weight $f=1_A+\sum_i\mu_i$ the gradient is $6 f^{*3}*\widetilde f^{*2}$, with $\widetilde f(x)=f(-x)$. Start with uniform menu distributions. Select a gradient-minimizing option per group, then move toward that vertex by line search. Use sixteen iterations with bisection on the line derivative. If $v$ is the minimizing vertex including the core, convexity bounds the residual objective error by $\langle\nabla E_3(f),f-v\rangle$. The implementation uses floating point for this diagnostic. Compare the largest-weight selection per group with six independent randomized selections. The largest-weight selection attained the smallest energy in all five trials. This empirical rule has no general rounding guarantee.

\begin{center}
\small
\begin{tabular}{@{}rrrrrrrr@{}}\toprule
$(q,d,k)$&$N$&$|A|$&holes&groups&flexible&$|C|$&$\min r_{3,C}$\\\midrule
$(5,2,2)$&15625&50&3690&51&21&101&12\\
$(5,2,3)$&15625&75&141&17&17&92&3\\
$(7,2,3)$&117649&147&1160&52&41&199&3\\
$(11,2,3)$&1771561&363&19110&214&144&577&12\\
$(5,3,3)$&1953125&375&21830&223&148&598&12\\\bottomrule
\end{tabular}
\end{center}
Flexible groups have at least two stored options. The last column is the minimum ordered representation count over all residues after completion. In the same order the energies are
\begin{center}
\small
\begin{tabular}{@{}rrrr@{}}\toprule
Core & First option & Fractional iterate (rounded) & Selected set\\\midrule
1698770&73412711&71329726&72908729\\
13859259&43182728&41744682&42919262\\
104665035&573230119&557856262&571219117\\
1576656537&21972062155&21501865800&21942608443\\
1745312121&24682887952&24169767047&24652804174\\\bottomrule
\end{tabular}
\end{center}
The first option means the first stored shift in each menu. The fractional column is an approximate real objective rounded to the nearest integer. The other columns are exact. A separate verifier reconstructs every core from its tables, enumerates ordered pair counts, adds shifted pair counts to obtain triples, and checks disjoint menus, the full hole partition and every allowed shift. It checks both integral selections without Fourier transforms.

In the largest example the selection improves on the first option by $0.122\%$. The cardinality lower bound $598^6/1953125$ is already $94.98\%$ of the selected energy. The normalized energy increases from about $894$ to $12622$ on completion. Shortening the list of necessary shifts is therefore a more consequential objective here than refining the distributions on the same disjoint menus. These five examples give no asymptotic estimate on that length.

\section*{Use of AI tools}
This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research.


\begin{thebibliography}{BHS}
\bibitem{BHS} J. Bell, K. Hare and J. Shallit, \href{https://arxiv.org/abs/1710.08353}{When is an automatic set an additive basis?}, Proc. Amer. Math. Soc. Ser. B 5 (2018), 50--63. \href{https://doi.org/10.1090/bproc/37}{DOI}.
\bibitem{GL} A. Godbole, C. M. Lim, V. Lyzinski and N. Triantafillou, \href{https://arxiv.org/abs/1110.1745}{Sharp threshold asymptotics for the emergence of additive bases}, Integers 13 (2013), Article A14. \href{https://doi.org/10.5281/zenodo.10171793}{DOI}.
\bibitem{MacK} A. MacKenzie, \href{https://github.com/xyzzyy/erdos-1192/blob/v2.0.0/paper/main.tex}{Additive bases of order $r$ whose representation function has second moment $O(x\log\log x)$}, GitHub v2.0.0 (2026), \href{https://doi.org/10.5281/zenodo.25510616}{Zenodo v2.0}.
\bibitem{Cardi} J. Cardi, \href{https://github.com/devvv1337/mathematical-results/blob/277ea464f54b23e64b2405261a4d69a981f8193c/erdos-1192/thin-bases/proof.pdf}{Thin additive bases and the distribution of representation counts}, preprint, 12 December 2026.
\bibitem{Words} C. M. Hong, \href{https://doi.org/10.5281/zenodo.25466756}{Binary word frequencies in moving intervals for signed prime Lambert sums}, Zenodo (2026), doi:10.5281/zenodo.25466756.
\end{thebibliography}
\end{document}